\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,allcolors=blue!50!black,
 pdfauthor={Christopher D. Long},
 pdftitle={The Arithmetic of the Equal-Mass Sunrise Feynman Integral}]{hyperref}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\A}{\overline{\mathbf Q}}
\newcommand{\T}{\mathbf T}
\newcommand{\dd}{\mathrm d}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\trd}{\operatorname{trdeg}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Bfield}{\mathcal B}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\ZP}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026}
\title{The Arithmetic of the Equal-Mass\\[2pt] Sunrise Feynman Integral}
\author{Christopher D. Long}
\date{14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine all polynomial relations among the values of the
two-dimensional equal-mass sunrise Feynman integral and its derivatives
at a smooth algebraic parameter. The integral and its first derivative
are algebraically independent over a field containing the pure, mixed
Tate and $1$-motive periods over the algebraic numbers. The inhomogeneous
Picard--Fuchs equation and its derivatives generate the full ideal of
relations. The result holds jointly at parameters with pairwise
non-isogenous elliptic curves. We prove that the underlying extension
of real mixed Hodge structures is non-split at every smooth complex
fiber. To pass to numbers we apply OpenAI's finite-precision comparison
theorem at a point. We also prove functional independence over the
field of the homogeneous elliptic solutions and their derivatives.
\end{abstract}

\section{The integral and the results}\label{intro}
The sunrise graph has two vertices joined by three internal edges.
Take equal nonzero masses in two space-time dimensions and let $s$
be the external momentum squared in units of the common mass squared.
We study the dimensionless integral in the normalization of
Bloch and Vanhove \cite[(5.2)]{BV}. Put $U=\C\setminus\{0,1,9\}$ and
\begin{equation}\label{integral}
 F_s=(1+x+y)(x+y+xy)-sxy,\qquad
 S(s)=\int_0^\infty\!\int_0^\infty\frac{\dd x\,\dd y}{F_s}.
\end{equation}
Initially $s\in\C\setminus[9,\infty)$. Write $E_s$ for the projective
cubic obtained by homogenizing $F_s=0$. It is smooth on $U$.
At a point of $U$ choose any germ continued from $0<s<1$ and take
all derivatives on that germ. In particular, on the cut we use analytic
continuation. No additional loop-measure factor is included.

The differential equation relates all derivatives of order at least
two to $1,S,S'$. The arithmetic question is whether a new relation
can arise between the first two values at an algebraic parameter,
even after adjoining the periods of the elliptic curve. We show that it cannot.

Write $\A$ for the algebraic numbers in $\C$. Define $\Bfield$
to be the algebraic closure in $\C$ of the field over $\A$ generated
by the entries of period matrices of rational Nori motives over $\A$
satisfying either of the following conditions on their Hodge realizations.
\begin{itemize}
\item The weights $j$ with $\gr^W_j\ne0$ lie in an interval of length at most two.
\item Each $\gr^W_j$ is a direct sum of Tate structures.
\end{itemize}
We use rational Betti and algebraic de Rham bases. In particular
$\Bfield$ contains all pure periods, mixed Tate periods and periods
of $1$-motives in this setting, including the entire elliptic period
matrix and $2\pi i$. The restriction on the coefficient field matters
since $S(s)$ itself is a mixed period at algebraic $s$.

\begin{thm}[Arithmetic independence]\label{numerical}
Let $s_1,\ldots,s_m\in U\cap\A$. Suppose that the $E_{s_i}$ are
pairwise non-isogenous over $\C$. Then
\[
 \trd_{\Bfield}\Bfield\big(S(s_i),S'(s_i):1\le i\le m\big)=2m .
\]
For $m=1$ this holds at every smooth algebraic parameter, including
those giving complex multiplication.
\end{thm}

\begin{thm}[All derivative relations]\label{jets}
Set $p(s)=s(s-1)(s-9)$ and let $a\in U\cap\A$. In the polynomial
ring $\Bfield[X_0,X_1,\ldots]$, the kernel of evaluation
$X_r\mapsto S^{(r)}(a)$ is generated by the following affine linear
polynomials for $r\ge0$, with $X_{-1}=0$.
\begin{equation}\label{jet}
\begin{aligned}
 R_r(a;X)={}&p(a)X_{r+2}+(r+1)p'(a)X_{r+1}\\
 &+\bigl(r(r+1)(3a-10)+a-3\bigr)X_r
      +r^3X_{r-1}+6\delta_{r0}.
\end{aligned}
\end{equation}
Here $\delta_{r0}$ is the Kronecker delta. For derivatives through
order $N\ge1$ take just $0\le r\le N-2$.
The quotient is a polynomial ring on $X_0,X_1$. In the setting of
Theorem~\ref{numerical}, take one such list in separate variables for
each parameter. Together they generate the joint ideal.
\end{thm}
For example, at $a=2$ the first relation is
\[
 14S''(2)+19S'(2)+S(2)=6 .
\]
Every polynomial relation among these three numbers over $\Bfield$
is a multiple of this one. In particular the result determines the
relations among the actual values, beyond the formal reduction of
higher derivatives.

\begin{thm}[Geometry and functions]\label{main}
At every $s\in U$ the sign summand $M_s$ of the relative cohomology
in Section~\ref{geometry} is an extension
\[
 0\longrightarrow\Q(0)\longrightarrow M_s
 \longrightarrow H^1(E_s)(-1)\longrightarrow0
\]
which remains non-split over $\R$. Its Mumford--Tate group has
two-dimensional vector unipotent radical. As functions, $S,S'$
are algebraically independent over $\C(s)$ with the entries of a
fundamental matrix of the homogeneous elliptic equation adjoined.
\end{thm}

\paragraph{Context and method.}
Laporta and Remiddi \cite{LR} treated the equal-mass differential
equation. M\"uller-Stach, Weinzierl and Zayadeh \cite{MSW} derived
a second-order equation for arbitrary masses. Bloch and Vanhove
\cite{BV} expressed the equal-mass integral in terms of the elliptic
dilogarithm and described its extension of Hodge structures.
See also Bloch, Kerr and Vanhove \cite{BKV} for general masses and
Tapu\v skovi\'c \cite{Tap} for the motivic coaction. The graph is
also called the sunset graph.

Our starting point is a real splitting test involving two Wronskians.
One is a logarithmic integral on a torus with a strict sign off a real
ray. The other detects every remaining smooth point. This gives the
full group of translations at an individual fiber, including special
fibers where the pure Mumford--Tate group drops. The functional
statement uses a separate monodromy argument. For numerical values we
invoke OpenAI's Theorem~7.6(ii) \cite{O} and verify the geometric and
arithmetic hypotheses in Section~\ref{comparison}. We show there that
the translations fix all allowed coefficients simultaneously.
Section~\ref{jetproof} then proves Theorem~\ref{jets} by elimination.
Section~\ref{examples} gives exact counts and an infinite family.

\section{The relative class and the two rows}\label{geometry}

Blow up the three coordinate vertices of $\mathbf P^2$ to obtain
$P$. Denote the strict transform of the cubic again by $E_s$.
Take $X=P\setminus E_s$ and $D$ the part in $X$ of the total
coordinate triangle. For example at the origin $y=xv$ gives
$F_s/x=1+v+O(x)$. The pole misses the lifted positive corner,
and the factor $x$ cancels in the two-form. Each of the six
components of the boundary has one puncture away from its two
nodes. For the strict transform of a coordinate line the puncture
is the point with the other coordinates opposite. Thus $D$ has
the cohomology of a hexagon. Its $H^1$ is $\Q(0)$ with the sign
action of $S_3$, since a transposition reverses the hexagon and a
three-cycle preserves its orientation.

The components are affine lines, so $H^2(D)=0$ as well.
The cubic is smooth for $s\in U$ by the Weierstrass model below
(the three coordinate vertices are smooth by their linear terms).
The Gysin sequence gives $H^1(X)=0$ since $[E_s]\ne0$, and
\[
 0\to H^2(P)/\Q[E_s]\to H^2(X)\to H^1(E_s)(-1)\to0 .
\]
The divisor part has no sign summand, being a quotient of a trivial
line and a permutation module on three exceptional divisors.
The pullback of the projective form has just a simple pole along
$E_s$. Indeed the cancellation in the blow-up chart above occurs
at all three vertices by symmetry. The projective numerator of $\Omega=\dd x\wedge\dd y/F_s$
is alternating. The residue of $\Omega$ is a nonzero holomorphic differential,
so the sign character occurs on $H^{1,0}(E_s)$. The action on
rational cohomology commutes with conjugation of coefficients, hence
the same character occurs on $H^{0,1}(E_s)$.
Taking sign in the sequence of the pair gives the extension of
Theorem~\ref{main} with $M_s=H^2(X,D)^{\rm sgn}$. Compare the
pullback construction in \cite[(6.20), Lemma~6.21]{BV}.

For $s\in(0,1)$ the lifted positive triangle $\Delta$ has boundary a generator
of the hexagon. Its relative homology class, projected by the rational
sign idempotent, lifts the oriented generator of boundary homology. Its pairing with
$\Omega$ is $S$. Normalize the rational boundary class to pair to one with
$\partial\Delta$. Its de Rham representative can be taken to be a
rational cocycle on the dual hexagon, so its comparison entry is one.
The form pulls back to zero on each boundary curve,
so $(\Omega,0)$ represents a relative $F^2$ class in the logarithmic
complex. Griffiths transversality gives $\nabla_s\Omega\in F^1$, with period $S'$ against the flat triangle.
The other two rows in a period matrix come from tubes over elliptic
cycles. Their entries on these classes are
\[
 T_\gamma(s)=2\pi i\int_\gamma\operatorname{Res}\Omega,
 \qquad T_\gamma'(s).
\]
Indeed the tube identity follows by integrating around the normal
circle. The tubes span the dual of the sign quotient by the residue
isomorphism. In particular they have \emph{real} Betti coefficients
when $\gamma$ does. Local topological triviality applies to the
smooth family of transverse divisors on $P$ over $U$.

\section{Differential equations and real periods}\label{pfsec}

\paragraph{The Picard--Fuchs equation.}
For $p=s(s-1)(s-9)$ set $Lh=(ph')'+(s-3)h$. We use the equations
in the normalization of Bloch and Vanhove \cite[(4.13), (5.1)--(5.2)]{BV},
\begin{equation}\label{PF}
 LT_\gamma=0,\qquad LS=-6 .
\end{equation}
We recall the calculation to fix the sign and scale of the
inhomogeneous term. Both enter the splitting test.

Put $a=x+y$, $t=(a+1-s)/a$, $Y=t(1-t)(x-y)/2$ and
$P_s(t)=t^3+(s^2-6s-3)t^2/4+st$. Direct substitution gives
$\Omega=\dd t\wedge\dd Y/(Y^2-P_s(t))$ on each fiber.
The inverse is $x,y=(s-1\pm2Y/t)/(2(1-t))$ on the common
open set. The discriminant of $Y^2=P_s(t)$ is $s^2(s-1)^3(s-9)$.
In particular this birational model has genus one on $U$, which
also gives smoothness of the plane cubic. The residue is
$\pm\dd t/(2Y)$, with the sign depending on convention.
For differentiation in the next identity hold $t$ fixed. The
elliptic differential satisfies
\[
 L_s(\dd t/Y)=\dd_t(B/Y^3),\qquad
 2B=(s^2-2s+9)t^2-(s^2-6s+21)t^3-4(s-3)t^4 .
\]
Multiplication by $Y^5$ reduces the equality to a polynomial
identity. One may represent cycles away from the branch points and
lift fixed paths in the $t$-line locally in $s$. Integration gives
the first equation.

For the second, write $K=K_0(z)$ for the modified Bessel function,
$D_z=z\,\dd/\dd z$ and
$M_n=\int_0^\infty z^{2n+1}K^3\,\dd z$. Expanding at zero gives
$c_n=[s^n]S=4M_n/(4^n n!^2)$ as in \cite[(5.4)]{BV}.
Indeed use the two Laplace variables $u,v$ for the inverse powers of
$1+x+y$ and $1+1/x+1/y$ in the logarithmic measure.
Integrating in $x,y$ gives $(2K_0(2\sqrt{uv}))^2$, and changing
to $z=2\sqrt{uv}$ leaves a third Bessel factor from the ratio.
Explicitly, with $u=ze^w/2$, $v=ze^{-w}/2$, the Jacobian is $z/2$
and $\int_{\R} e^{-z\cosh w}\dd w=2K_0(z)$.
All integrands in this coefficient calculation are nonnegative.
For $G=K^3$ the equation $D_z^2K=z^2K$ gives
\[
 D_z^4 G=z^2(10D_z^2+20D_z+12)G-9z^4G.
\]
Integrate against $z^{2n}\dd z/z$. At infinity the boundary terms
vanish exponentially. At zero $K=-\log(z/2)-\gamma+O(z^2|\log z|)$
with differentiated expansion, so $D_z^3G\to-6$.
For $n=0$ this gives $9M_1-12M_0=-6$. For $n\ge1$ it gives
\[
 9(n+1)^2 c_{n+1}-(10n^2+10n+3)c_n+n^2c_{n-1}=0.
\]
Since $9c_1-3c_0=-6$, this proves \eqref{PF} first near zero,
then by continuation. The integral there is analytic by
$F_0/(xy)\ge9$ and integrability at zero momentum.

\begin{lem}\label{real}
On $0<s<1$ there are real positive solutions $u,f$ of the
homogeneous equation such that $iu,f$ form a real basis of tube
periods. Here $u(0)=1$ is regular at zero and $f(1)=1$ is regular
at one. Moreover, with normalized Haar measure on the unit two-torus,
\begin{equation}\label{torus}
 u(s)=\int_{\T^2}\frac{\dd\mu}{1-sT/9},\qquad
 T=|1+e^{i\theta}+e^{i\phi}|^2 .
\end{equation}
\end{lem}
\begin{proof}
Here we determine the phases by real intervals on the Weierstrass
model. Write $P_s(t)=t(t-e_-)(t-e_+)$ with
\[
 A=(s^2-6s-3)/4,\qquad
 e_\pm=\tfrac12(-A\pm\sqrt{A^2-4s}).
\]
On $(0,1)$ we have $0<e_-<e_+$ since $A<0$ and
$16(A^2-4s)=(s-1)^3(s-9)>0$.
Lift the successive intervals $[0,e_-]$ and $[e_-,e_+]$ on one
sheet and return on the other. On the first the square root is
real and on the second purely imaginary. Thus their periods of the
residue are real and imaginary respectively, both nonzero. The
\emph{tube} periods have an extra $2\pi i$, so they are imaginary and
real respectively. In particular the two cycles are independent over
$\R$ and span real elliptic homology. The intervals vary continuously
and give flat classes. With fixed real rescalings of the tubes,
the two corresponding functions are $iu$ and $f$, where
\[
 \begin{aligned}
 u(s)&=\frac{\sqrt3}{2\pi}
 \int_0^1\frac{\dd v}{\sqrt{v(1-v)(e_+-e_-v)}},\\
 f(s)&=\frac1{\pi}
 \int_0^1\frac{\dd v}{\sqrt{v(1-v)(e_-+(e_+-e_-)v)}} .
 \end{aligned}
\]
Indeed use $t=e_-v$ and $t=e_-+(e_+-e_-)v$.
The limits $(e_-,e_+)\to(0,3/4)$ at zero and $(1,1)$ at one
give $u(0)=f(1)=1$ by dominated convergence for the respective
integrals. At $0,1,9$ the indicial equation has a double zero
exponent, with one analytic solution up to scale and the other
logarithmic by reduction of order. Boundedness therefore gives
regularity at the claimed endpoints.

At zero $e_-\asymp s$. In the integral for $f$, put
$\delta=e_-/(e_+-e_-)$ and factor out $(e_+-e_-)^{-1/2}$.
Replacing $(1-v)^{-1/2}$ by one costs $O(1)$ uniformly, by
integrability of $((1-v)^{-1/2}-1)/v$. The integral left is
$2\operatorname{arsinh}(1/\sqrt\delta)$.
Thus $f(s)=-(2/(\pi\sqrt3))\log s+O(1)$.
In the logarithmic solution the log multiplies a constant times
$u$, so this also determines its derivative to leading order.
In particular the solutions are independent over $\C$ and
$p(uf'-u'f)=-6\sqrt3/\pi$ by constancy and the limit at zero.

For \eqref{torus}, $h(w)=\int_{\T^2}(T-w)^{-1}\dd\mu$ at $|w|>9$
is a constant multiple of an absolute period of $\Omega$ on
$|x|=|y|=1$, since $F_w/(xy)=T-w$ there. Since $\Omega$ is alternating, its torus integral sees only the
sign projection of the torus class. The residue isomorphism therefore
gives $L_wh=0$.
A direct change of variables gives
$L_s[-9h(9/s)/s]=(-9/s)(L_wh)(9/s)$. The transformed solution
is regular with value one at zero, proving the formula.
\end{proof}

\section{A real splitting would force two Wronskian conditions}

For any two functions write $[g,h]=p(gh'-g'h)$. By
Lemma~\ref{real}, $[u,f]$ is a nonzero real constant. In particular
$\Omega,\nabla_s\Omega$ are independent modulo the boundary at every
smooth point, and form a basis of $F^1 M_{s,\C}$ since the quotient
has types $(2,1),(1,2)$ and the kernel has type $(0,0)$.
In a real Betti frame the period matrix, with forms in columns, is
\begin{equation}\label{matrix}
 \begin{pmatrix}1&S&S'\\0&iu&iu'\\0&f&f'\end{pmatrix}.
\end{equation}
The rows correspond to Betti homology and the columns to de Rham
classes. The real rescalings of the two tube cycles are used only
in testing splitting. For arithmetic statements we restore rational
cycles and keep the first row unchanged.

A real splitting would give a real retraction onto the first line
killing $F^1$. At the point in question it would force
\[
 (S,S')=a(iu,iu')+b(f,f'),\qquad a,b\in\R .
\]
The coefficients here are pointwise, with no differentiation of
$a,b$. Consequently
\begin{equation}\label{conditions}
 \Im [u,S]=0,\qquad \Re [f,S]=0 .
\end{equation}
Parallel transport uses real cycles so the test holds for continued
branches. Changing the lift of the boundary adds a real tube
combination and leaves the two tests unchanged for fixed $iu,f$. More explicitly, with
$W=[u,f]$, $a=i[f,S]/W$ and $b=[u,S]/W$ are the unique complex
coefficients. Together the two conditions are also sufficient.
Subtract the real combination from the top row to obtain a real
functional taking the boundary class to $1$ and killing $F^1$.
This respects both filtrations. Under a change of real tube basis
the two imaginary parts transform by an invertible real matrix,
and changing the lift only shifts the coefficients by real numbers.
Thus simultaneous vanishing is invariant. One convenient path to
each point suffices, even if the individual tests mix on another path.

\begin{prop}\label{nosplit}
At every $s\in U$ at least one condition in \eqref{conditions} fails.
\end{prop}
\begin{proof}
For either homogeneous solution $g$, equation \eqref{PF} gives
\begin{equation}\label{key}
 [g,S]'=-6g.
\end{equation}
Use paths from $(0,1)$ through the upper or lower half-plane.

\paragraph{Nonreal points and the real ray above one.}
Both $u$ and $S$ are regular at zero, so $[u,S](0)=0$. By
\eqref{torus}, with the logarithm continued from zero,
\[
 [u,S](s)=-6\int_{\T^2} \frac{-\log(1-bs)}{b}\,\dd\mu ,
 \qquad b=T/9\in[0,1].
\]
At $b=0$ use the value $s$. The integral defines the primitive on the
slit plane by local domination. In the upper half-plane every
integrand has positive imaginary part, with opposite sign below.
For $x>1$ the upper boundary value of the imaginary part of the
integral is
\[
 \pi\int_{b>1/x}\frac{\dd\mu}{b}>0.
\]
Indeed the level set has measure zero, the strict inequality holds
near the maximum $b=1$, and the imaginary integrands are uniformly
bounded for $s$ near $x$ by separating $b<1/(2x)$ from its
complement. The lower boundary has opposite sign. At each smooth
point of that ray the continued ODE solution has a local holomorphic
branch, so these limits suffice even above the physical threshold.
This contradicts the first condition.

\paragraph{The real ray below one.}
The functions $f,S$ are regular at one, so $[f,S](1)=0$.
On $(0,1)$ this gives $[f,S](x)=6\int_x^1 f(t)\dd t>0$.
Continue over a small upper semicircle about zero.
For $t<0$, $u(t)>0$ by \eqref{torus}. The two tube periods
$iu(t),f(t)$ remain real-linearly independent by the period lattice
of $E_t$, whence $\Re f(t)\ne0$. Its sign is positive near $0^-$ by the negative coefficient
of $\log s$ computed in Lemma~\ref{real}, since $\Re\log t=\log|t|$
on both sides.
The sign therefore remains positive throughout $(-\infty,0)$.
The small semicircle contributes $O(\epsilon|\log\epsilon|)$ to
the integral of $f$. Thus
\[
 \Re[f,S](x)=6\int_x^0\Re f(t)\dd t+6\int_0^1 f(t)\dd t>0
 \quad(x<0),
\]
contradicting the second condition. This covers $U$.
\end{proof}

For example, at $s=2$ the first discrepancy on the upper continuation is
\[
 \Im[u,S](2)=-6\pi\int_{T>9/2}\frac{9}{T}\,\dd\mu\le-3\pi/8 .
\]
Indeed $|\theta|,|\phi|\le\pi/4$ gives $T\ge(1+\sqrt2)^2>9/2$ on a set of mass $1/16$, and $9/T\ge1$. Bloch and Vanhove \cite[Lemma~6.16]{BV} split the divisor
contribution in absolute cohomology. The extension tested here
comes from the boundary in relative cohomology.

\section{Translation groups and functional independence}

Put $V_s=H^1(E_s)(-1)$. In the category of graded-polarizable rational
mixed Hodge structures the Mumford--Tate group is the Tannaka group
of the subcategory generated by the indicated object. We use the
Betti fiber functor, with the conventions of \cite{And}. Its quotient on the weight gradeds is reductive,
and the kernel acts by strictly weight-lowering corrections, hence is
unipotent. For $M_s$ this kernel is a vector subgroup of
$\Hom(V_s,\Q(0))=V_s^\vee$. It cannot vanish, since a reductive group
would split the sequence rationally and therefore over $\R$, contrary
to Proposition~\ref{nosplit}. The rational Hodge structure $V_s$ is
simple even in the CM case. A one-dimensional rational substructure
of odd weight is impossible by Hodge symmetry. Conjugation by the pure quotient makes the radical a Hodge
subobject of $V_s^\vee$. Hence the whole two-dimensional vector
group occurs.

Concretely let $B_s$ denote the $2\times2$ lower right block of
\eqref{matrix}, now in a rational tube basis. A translation changes
the first period row by
\begin{equation}\label{translation}
 (S,S')\longmapsto(S,S')+\lambda B_s,\qquad
 \lambda\in\C^{1\times2}
\end{equation}
after complexification. We let $\lambda$ parametrize the
upper right block acting on the matrix of integrals. Inversion
of a translation replaces $\lambda$ by $-\lambda$. Since $\det B_s\ne0$, the stabilizer inside translations
is trivial for both entries and one-dimensional for $S$ alone.
Fixing the full pure period matrix and Tate period leaves exactly
these translations in the joint group of the sunrise and its pure data.

\paragraph{The varying parameter.}
Analytic continuation around loops acts on the affine space of
solutions of $Lh=-6$. Its linear part is the homogeneous monodromy in $\SL_2$ by the constant
Wronskian. At zero and one the two nontrivial logarithmic
unipotents have distinct fixed lines by Lemma~\ref{real}.
Their powers are Zariski dense in the respective one-parameter
subgroups, which generate $\SL_2$ in a basis of these two lines.
Thus the Zariski closure of the affine group has kernel on its
linear part either zero or all translations by irreducibility.

A zero kernel would give a reductive group and a fixed point
(split the linear representation obtained by adding a constant
coordinate). There would be a single-valued solution $h$ of
$Lh=-6$ on $U$. It is meromorphic on the sphere. Indeed the regular
singular homogeneous equation has local solutions of at most
power-log growth also at infinity (the two coefficients after
normalization are $O(s^{-1})$ and $O(s^{-2})$), and variation of constants
using \eqref{key} gives the same growth for a particular solution
on finite sectors. Single-valuedness then gives poles at worst.
At a finite simple zero $a$ of $p$, a term $c(s-a)^{-m}$ with
$m>0$ would produce $p'(a)m^2 c(s-a)^{-m-1}$. Thus there are no
finite poles. A polynomial of degree $m\ge0$ and leading coefficient
$c\ne0$ produces leading term $(m+1)^2cs^{m+1}$, again impossible.

Full translations follow. A polynomial relation over the field
of the homogeneous fundamental matrix and $\C(s)$ can be cleared
of denominators and continued round all loops. At a regular base
point where a coefficient is nonzero the resulting polynomial in
the affine monodromy entries vanishes on its Zariski closure.
Restricting to translations fixes the coefficients and sweeps out
the entire plane of value and derivative, a contradiction. This
finishes Theorem~\ref{main}. Functional independence alone does
not settle specializations.

\newpage
\section{From comparison at a point to numbers}\label{comparison}

We need the following consequence of the finite-precision
comparison theorem of OpenAI \cite[Thm.~7.6(ii)]{O}. We spell out
the specialization to a point, following the argument of Goel
\cite[Thm.~5.2]{Goel}. We also use the geometric presentation
lemma of Long and Le Blanc \cite[Lemma~4.1]{Long}. A bound relative
to the field of all ordinary periods would be vacuous here.

\begin{lem}[Comparison at a point]\label{tangent}
For a finite direct sum of compatibly presented path-geometric
systems on $\operatorname{Spec}\A$, including a Tate line,
write $c$ for comparison from Betti to de Rham and $G$ for the
Mumford--Tate group. Every polynomial over $\A$ in the comparison
entries and inverse entries vanishing at $c$ has differential zero
along $c\Lie(G)_\C$. In fact such a relation holds on $cG(\C)$,
with the inverse entries evaluated by inversion.
\end{lem}
\begin{proof}
Use \cite[Def.~6.7, Thm.~7.6(ii)]{O} with no free coordinates and
a fixed marking. Write $c$ as a tuple of forward matrices, one for
each summand, keeping the Tate slot separate. In the ordinary
ultrapower (regime U) with infinite scale and $g=0$, the constant
tuple of matrices and inverses is moderate, since all its entries
are standard finite numbers. The comparison graph is a singleton in this marking.
The \emph{last sentence} of (ii) gives a representative with gap on
the graph. Here gap means that a low polynomial taking a negligible
value at the representative must vanish there. Hence that representative is $c$ itself. Moderateness
alone would not give gap. The base locus is the point, so the
generic group $M_X$ is the joint fiber group $G$, even at a CM point.

By the exact-locus and gap lemmas of \cite[\S7.5]{O},
the residue low locus $Y$ is the exact low locus of $c$. In particular
it satisfies every fixed algebraic equation over $\A$ holding at $c$.
A finite list of these is low since it has standard degrees, heights
and a single common number field of standard degree. The frame
entries can vary on $Y$ even though they are fixed on the graph.
With $\Phi(\sigma)=c^{-1}\sigma$, part (ii) gives
\[
 c^{-1}T_cY=\Lie(G)_{\!{}^*\C}
\]
on the forward matrix slots, with inverse slots determined by their
equations. Thus for standard $X\in\Lie(G)_\C$ the differential
of each fixed relation vanishes on
$(cX,-Xc^{-1})$. This is an ordinary complex equality. In particular
the period matrix of integrals is the \emph{inverse} comparison
in rational Betti and algebraic de Rham bases. The real normalizations
of Lemma~\ref{real} have no role in the algebraic equations.

For the last assertion, let $I$ be the ideal over $\A$ of relations
at $c$ in the coordinate ring of the product of general linear
groups. For $X$ in a rational basis of $\Lie G$ the vector field
$\sigma\mapsto\sigma X$ is algebraic over $\A$. The preceding
differential statement says its derivation preserves $I$.
All iterated derivatives of each relation along these fields vanish
at $c$. Taylor expansion on products of exponentials, then connectedness
of the Mumford--Tate group, gives vanishing on $cG(\C)$.
In inverse coordinates the orbit is $G(\C)c^{-1}$.
\end{proof}

\paragraph{Verification of the geometric input.}
All fibers used for numerical statements are algebraic.
The surface $X$ of Section~\ref{geometry} is affine since $E_s$ is anticanonical on the blow-up
of three noncollinear points, a degree-six del Pezzo surface.
Its six boundary components are simple normal crossings.
Definition~6.7 of \cite{O} requires subquotients of finite sums
of twisted top cohomologies of smooth affine varieties with compatible
Betti, de Rham and dyadic realizations. Here we can take constant
coefficients. In particular the suspension of \cite[Lemma~4.1]{Long} realizes
$H^2(X,D)(-6)$ as a summand of $H^8(Z)$ of a smooth affine
eightfold. Over $X$ introduce six equations
$u_i v_i=s_i$ with $s_i$ the section defining $D_i$,
$u_i$ scalar and $v_i$ in $\mathcal O_X(D_i)$. The result is affine as a closed subvariety of a vector
bundle over $X$. Each equation with $(u_i,v_i)\ne(0,0)$ has a
nonzero derivative in its own fiber variables. The remaining
equations have independent base differentials by transversality. The product of $1-\tau_i^*$, where $\tau_i$ replaces
$(u_i,v_i)$ by $(1,s_i)$, selects the summand. On the open with all $u_i\ne0$ the pair is
$(X,D)\times\mathbf G_m^6$, and the projector selects the six
degree-one torus factors. With $Z_D$ the inverse image of $D$ and
$Z^\circ$ the open just described, first compare $(Z,Z_D)$ to $Z$.
On any intersection of preimages over $D_i$, a corresponding
factor $u_iv_i=0$ contracts to $(0,0)$ and then moves to $(1,0)$,
so $1-\tau_i^*$ kills its cohomology. The closed-cover spectral
sequence and idempotence show that the product kills $H^*(Z_D)$.
Second, restriction of relative cohomology to the open pair is an
isomorphism. On small base polydisks meeting $D$ at the center,
trivialize the bundles and use the vanishing sections as coordinates.
Scale them by $\lambda^2$ down to zero, scaling both corresponding
fiber variables by $\lambda$ on $Z$, and keeping the other $u_i$
fixed. On $Z^\circ$ keep every $u_i$ fixed. Solve for the remaining
$v_i$ in each case. Both homotopies preserve the pairs and end in
their boundaries. This gives zero relative stalks for ordinary
derived direct image along $D$, and off $D$ the two pairs agree.
The isomorphisms use algebraic arrows of pairs, the projector and
K\"unneth. The topological argument checks the Betti maps, so
compatibility transfers the result to the other two realizations.
Thus $H^2(X,D)(-6)\simeq\epsilon H^8(Z)$, with $\epsilon$ the
product projector. Take sign on the relative object and undo the twist.

For the auxiliary motives, \cite[Lemma~4.1]{Long} supplies finite
presentations by twisted top cohomologies in the category of rational
Nori motives. The three realizations preserve these subquotients.
In particular this use of the lemma does not require an arbitrary
Hodge subobject to be motivic. Resolution supplies smooth projective
compactifications with simple normal crossings boundary for the
affine generators. All finite algebraic data descend to a number field.
Choose integral Betti lattices modulo torsion and induced full lattices
on rational subquotients.
The geometric lattice modulo four is constant on a point.
A finite extension of the number field stabilizes the chosen dyadic
lattices since each stabilizer is open. The unit on a point is an
allowed anchor by \cite[Def.~6.5]{O}. We include a Tate line and
all summands in the same application. For the claim over the
elliptic field alone the explicit eightfold and Tate twists suffice,
since $H^1(E_s)$ is obtained from the quotient by untwisting.

\begin{proof}[Proof of Theorem~\ref{numerical}]
Take the direct sum of all $M_{s_i}$, any finite list of auxiliary
objects in the definition of $\Bfield$, the pure elliptic objects
and a Tate line. Write $G$
for the joint Mumford--Tate group including weights, and $N$ for its unipotent radical.
The projections to the individual Mumford--Tate groups are
surjective by Tannakian duality. The radical maps onto each
individual radical, since its image is normal unipotent and the
remaining quotient is reductive.

Consider the weight filtration on $\Lie N$ inside the direct sum
of the endomorphism structures of the individual summands. This is
a Hodge substructure by the adjoint action, and projection maps
are strict. The target for each sunrise radical is $V_{s_i}^\vee$,
pure of weight $-3$. They are pairwise nonisomorphic simple Hodge
structures. Indeed, after clearing denominators on homology,
a rational Hodge isomorphism gives a complex linear map of the
universal covers respecting the lattices, hence an isogeny. Thus
$\gr^W_{-3}\Lie N$ maps onto their direct sum by semisimplicity.
There are no contributions on the auxiliary objects at weight $-3$.
For weight range at most two the endomorphism weights are between
$-2$ and $2$, and for Tate gradeds they are even.

To see that all auxiliary matrices can be fixed \emph{exactly},
choose a Levi subgroup over $\Q$ and use the central weight
cocharacter of the graded group lifted to it. Its eigenspaces split
the weight filtration, also on endomorphisms and the adjoint
representation. Equivalently one can use the complex functorial
Deligne splitting. The degree $-3$ lifts just found have zero
component on every auxiliary summand, and act on the sunrise
blocks by arbitrary independent translations. Exponentiating gives
the corresponding vector subgroup over $\C$.

Write $K_0$ for the field over $\A$ generated by the finitely
many auxiliary comparison matrices. The selected entries $S(s_i),S'(s_i)$
are entries of inverse comparison in the bases of Section~\ref{geometry}.
Indeed the algebraic Gauss--Manin connection on the family makes
$\nabla_s\Omega$ an algebraic de Rham class at $s_i$, and the
continued chains give rational Betti functionals. The rational sign
projector does not change their pairings with sign classes.

A polynomial relation over $K_0$ gives, by clearing denominators
nonzero at the comparison point, a polynomial relation over $\A$
on the joint frame. By Lemma~\ref{tangent} it persists on the whole
orbit. On the translation subgroup the cleared denominators and
coefficients are constant, whereas \eqref{translation} and the
invertibility of each tube block allow arbitrary values in $\C^{2m}$.
Consequently every coefficient of the proposed relation vanishes.
Taking the directed union over finite auxiliary lists preserves
independence. Passing to its algebraic closure does too, by invariance
of transcendence degree under algebraic base extension.
\end{proof}

\paragraph{A useful distinction.}
For a list $A$ of rational functions defined over $\A$ and regular
at the joint comparison $c$, Lemma~\ref{tangent} gives
\[
 \dim\overline{A(cG(\C))}\ \le\
       \trd_{\A}\A(A(c)).
\]
Here the orbit is restricted to the domain of $A$. Indeed its image
lies in the complexification of the $\A$-Zariski closure of $A(c)$
by clearing denominators. Equality follows if the orbit itself
descends to $\A$, since then $c$ lies in that descended variety.
For the sunrise entries the full translation image already gives
the required lower bound. The dimension of the group before projection
by itself would not suffice.

\section{Relations among derivatives}\label{jetproof}

\begin{proof}[Proof of Theorem~\ref{jets}]
Differentiate $LS=-6$ in \eqref{PF} $r$ times \emph{before}
specializing. The product rule for $(pS')^{(r+1)}$ gives the
coefficients of $S^{(r+2)}$ and $S^{(r+1)}$ in \eqref{jet}.
For the two remaining derivatives use
\[
 \binom{r+1}{2}p''=r(r+1)(3s-10),\qquad
 \binom{r+1}{3}p'''+r=r^3.
\]
The constant source contributes only for $r=0$. This proves the
vanishing of each $R_r(a;X)$.

For $N\ge2$ quotient $\Bfield[X_0,\ldots,X_N]$ by
$R_0,\ldots,R_{N-2}$. Each equation has leading coefficient
$p(a)\ne0$ in its newest variable. Successive substitution defines
an inverse to the natural map from $\Bfield[X_0,X_1]$ to this
quotient. By Theorem~\ref{numerical} evaluation on the latter two
variables is injective. Thus the displayed generators give the
entire kernel, including all nonlinear consequences. The same
triangular elimination at the $m$ points leaves a polynomial ring
on $2m$ generators, again with injective evaluation. Every polynomial
uses only finitely many variables, proving the infinite assertion.
\end{proof}

This also gives the relation ideal over $\A$ by the identical
argument, since the generators have coefficients in $\A$. As functions
of $s$, the same relations with $a$ replaced by $s$ generate the ideal
over the field in Theorem~\ref{main}. At the excluded parameters
$p(a)=0$ this elimination fails, even when a particular branch is
regular there.

\section{Counts and an infinite family}\label{examples}

The Weierstrass equation above has
\begin{equation}\label{j}
 j(E_s)=\frac{(s-3)^3(s^3-9s^2+3s-3)^3}{s^2(s-1)^3(s-9)} .
\end{equation}
For non-CM elliptic curves the Mumford--Tate group on $H^1$ is
$\GL_2$ and its determinant gives the Tate character up to inversion.
Indeed the endomorphism algebra is $\Q$ in the non-CM case,
ruling out a torus acting irreducibly in dimension two. The derived
group is then $\SL_2$, and the weight homotheties give $\GL_2$.
For CM the action commutes with the imaginary quadratic field,
and the Hodge cocharacter and its conjugate generate both factors
of the resulting torus over $\C$.

For the non-CM case, the full elliptic period matrix therefore has
transcendence degree four by Lemma~\ref{tangent}. Indeed its orbit
is the variety of invertible two-by-two matrices. The determinant is a
nonzero algebraic multiple of $2\pi i$ by the cup product.
The first-kind period vector together with that determinant has
three independent coordinates. Any nonzero first column can be
completed to a matrix with any prescribed nonzero determinant. In the CM case choose eigenbases
over $\A$ for an algebraic CM endomorphism on both sides. The
comparison is diagonal in compatible order. Its two diagonal
entries move independently under the torus, while a first-kind
period and the determinant already recover both up to algebraic
factors. In each case the two sunrise entries add exactly two.
This yields the following transcendence degrees over $\A$.
\[
\begin{array}{lcc}
\toprule
 \text{Entries including } S,S' & \text{non-CM}&\text{CM}\\
\midrule
 S,S'\text{ only}&2&2\\
 \text{also first-kind periods and }2\pi i&5&4\\
 \text{also full elliptic matrix and }2\pi i&6&4\\
\bottomrule
\end{array}
\]
At $s=2$, $j=-15625/28$ is nonintegral, excluding CM by integrality
of singular moduli. Thus $2\pi i,\omega_1,\omega_2,S(2),S'(2)$
are algebraically independent over $\A$, where $\omega_1,\omega_2$
are the periods of a nonzero algebraic holomorphic differential on a
rational homology basis. At $s=3$, $j=0$. At $s=4$, $j=357911/2160$
is integral at seven, unlike $j(E_2)$, so $E_2,E_4$ are not isogenous.
Here we use that integrality of $j$ at a given finite place is
isogeny invariant, for example by monicity of the modular polynomial
in both variables and factorization of isogenies into cyclic ones.

\begin{cor}
The entire collection
\[
 \big\{S(s),S'(s):\,s\in\{2,3,4\}\cup
       \{9-\ell:\ell\text{ prime},\ \ell\ge11\}\big\}
\]
is algebraically independent over $\Bfield$.
\end{cor}
\begin{proof}
For $s=9-\ell$, the numerator of \eqref{j} reduces modulo $\ell$
to $(6\cdot24)^3$ and the denominator has valuation one.
All prime divisors of the denominators for the preceding smaller
primes are strictly smaller than $\ell$, as are those for $2,3,4$.
The curves are pairwise non-isogenous. Apply the theorem to every
finite subcollection.
\end{proof}

\subsection{A numerical example with rational bounds}

The following lower endpoints give enclosures of width $10^{-45}$
independent of the comparison theorem.
\[
\begin{aligned}
 S(2)&\colon\quad 2.612149086665525718110138001958250970398258547,\\
 S'(2)&\colon\quad 0.157530804329488880455845509922387053151122316 .
\end{aligned}
\]
Integrating first in $y$ at $s=0$ and using inversion in $x$ gives
\[
 c_0=2\int_0^1\frac{2\log(1+x)-\log x}{1+x+x^2}\,\dd x<6 .
\]
With $h=(2-x-x^2)/3$, replace the reciprocal by
$(1-h^{M+1})/(1+x+x^2)$ and $\log(1+x)$ by
$\sum_{j=1}^M(1-(1-x)^j)/(j2^j)$. Both are polynomial lower sums.
The total error is at most $6(2/3)^{M+1}+4\cdot2^{-M}$.
Use $\int_0^1-x^j\log x\,\dd x=1/(j+1)^2$ and $M=470$.
Propagate the two rational endpoints through the recurrence
in Section~\ref{pfsec} to $N=80$. Each coefficient increases with $c_0$
because its slope is $[s^n]u>0$ by \eqref{torus}.
Finally $0<c_n\le c_0/9^n$ follows from the positive integral.
With $r=2/9$ the two tails are bounded respectively by
\[
 \frac{6r^{N+1}}{1-r},\qquad
 \frac{6r^N}{9}\left(\frac{N+1}{1-r}+\frac{r}{(1-r)^2}\right).
\]
These estimates allow all cancellations in the inhomogeneous
recurrence to be handled by rational arithmetic.

\paragraph{Scope.}
For isogenous curves the simple Hodge structures in the joint
argument can repeat. Surjectivity to each factor then allows a
diagonal subgroup, so the argument does not by itself determine
joint relations in that case. Unequal masses and other dimensions
also require separate arguments.

\paragraph{Use of computational tools.}
OpenAI Codex was used extensively in developing the arguments,
drafting the manuscript, testing the deductions and writing the
checks. SageMath was used for exact identities, rational bounds and
independent numerical checks of analytic continuation. The proofs
above do not depend on numerical evidence.

\begingroup\raggedright
\endgroup
\end{document}